\documentclass[11pt,a4paper]{article}

\newcommand{\PaperTitle}{The quadratic cost of a common acyclic phase-type representation}
\newcommand{\RunningTitle}{The cost of a common acyclic representation}
\newcommand{\PaperSubject}{Probability theory and positive realizations}
\newcommand{\PaperDate}{%
  Version 2, 18 December 2026%
  \qquad \href{https://hexagonmath.org/2612.03885v1}{First version}}
\newcommand{\RevisionNote}{The formal proof now gives both upper bounds for every starting distribution.}
\newcommand{\AuthorName}{Niklas Friedrich Gerstner}
\newcommand{\AuthorEmail}{research@niklas.id}
\newcommand{\AuthorID}{0009-0003-0572-2408}
\newcommand{\Affiliation}{Independent Researcher}
\newcommand{\Keywords}{Phase-type distributions, absorption times, Coxian representations, acyclic order, maximum weight matching}
\newcommand{\MSC}{Primary 60J27, secondary 60E05 and 93B20}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,fancyhdr}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\AuthorName},
            pdfsubject={\PaperSubject},pdfkeywords={\Keywords}}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfinfoomitdate
\fi

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\TitleBlock}[1]{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries #1\par}
    \vspace{0.85em}
    {\large\AuthorName\par}
    \vspace{0.2em}
    {\small\Affiliation\par}
    {\small\href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}\quad
      \href{https://orcid.org/\AuthorID}{ORCID \AuthorID}\par}
    \vspace{0.45em}
    {\small\PaperDate\par}
    {\small\itshape\RevisionNote\par}
  \end{center}%
}
\newcommand{\Classifications}{%
  \par\smallskip
  \noindent\textit{Keywords.} \Keywords.\par
  \noindent\textit{2020 Mathematics Subject Classification.} \MSC.\par
  \smallskip
  \noindent{\small
  \hyperref[proof-checks]{Proof checks, p.~\pageref*{proof-checks}}\qquad
  \hyperref[ai-use]{Contributions and use of AI, p.~\pageref*{ai-use}}\par}
}

\newcommand{\one}{\mathbf 1}
\newcommand{\coef}{[z^{-1}]}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\dd}{\,\mathrm d}

\begin{document}
\TitleBlock{The quadratic cost of a common\\acyclic phase-type representation}
\begingroup
\small
\noindent\textbf{Abstract.}
A finite Markov chain can revisit states before absorption. How many
states does it take to remove all returns while preserving the
distribution of the absorption time from every starting state?
For a continuous-time chain with $n$ transient states and real
spectrum, we prove that $n\lceil n/2\rceil$ states always suffice.
The worst-case minimum grows quadratically. We construct rational
subgenerators with simple real spectrum and a single exit state
for which the minimum is $n^2/6+O(n)$. On these examples every
start, including any randomized start, needs fewer than $2n$ states
if it can use its own acyclic chain. For any number of starts
on these examples, a maximum weight matching gives the exact
worst-case cost even when each start has its own allowed groups
of states. The formula persists on an open set where every
transition and exit rate is positive. The upper bound counts sign changes in a
spectral expansion. The lower bound forces additional rates at
successive time scales by testing four consecutive coefficients.
\Classifications
\endgroup

\section{One chain for many starting conditions}

Suppose a job can return to an earlier stage of service. We want
a model that passes through its stages only once and gives the
same distribution of the time to completion. The new model may
start partway through its list of stages. For different types of
jobs we can change the probabilities of choosing each starting
stage. How much does it cost to keep the stages and their rates
the same for all types?

For one of the chains constructed below, the original model has
30 transient states. Whatever distribution we choose for the starting
state, we can reproduce its waiting time with at most 56 stages and
no returns. Two starting distributions can already require 80 stages
together. Nine can force 162, and 162 suffice for all possible starts.
Table~\ref{tab:orders} gives the intermediate values.

\begin{table}[htbp]
\centering
\caption{The largest minimum size for $p$ starts on the same
30-state chain. Each row of starting probabilities may change
in the new model. The transition rates must be shared.}
\label{tab:orders}
\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Number of starts $p$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
States needed & 56 & 80 & 100 & 118 & 132 & 144 & 152 & 158 & 162\\
Increase at this step & 26 & 24 & 20 & 18 & 14 & 12 & 8 & 6 & 4\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The cost of sharing a generator}

Let $T$ be an $n$ by $n$ transient subgenerator. Its off-diagonal
entries are nonnegative, its eigenvalues have strictly negative real
parts and its exit column $b=-T\one$ is nonnegative, where $\one$
is the column of ones. A \emph{start} is a probability row $\alpha$
on the transient states. Its absorption time has density and Laplace
transform
\[
 t\longmapsto \alpha\exp(tT)b,\qquad
 G_\alpha(z)=\alpha G(z),\qquad G(z)=(zI-T)^{-1}b .
\]
This is a phase-type (PH) law. There is no initial mass at absorption.

A subgenerator is \emph{acyclic} if the transient states can be
ordered so that every jump goes forward. For starts
$\alpha_1,\ldots,\alpha_p$, let $L_T(\alpha_1,\ldots,\alpha_p)$ be
the least number of transient states in one acyclic chain
that reproduces their laws, each with its own start. We count
neither the absorbing state nor the choice of a starting distribution.
Write
\[
 C_p(T)=\max_{\alpha_1,\ldots,\alpha_p}
             L_T(\alpha_1,\ldots,\alpha_p),\qquad C(T)=C_n(T).
\]
Throughout the main results $T$ has real spectrum. Finiteness will
follow from the construction below. A chain that works for the $n$
coordinate starts works for all their mixtures by linearity. Thus
$C(T)$ is the least size for \emph{all} starts at once, and
$C_p(T)=C(T)$ for $p\ge n$. In contrast, $C_1(T)$ allows a fresh
chain for every start.

\begin{theorem}[Uniform upper bound]\label{th:upper}
Every $n$-state transient subgenerator with real spectrum satisfies
\[
                         C(T)\le n\ceil{n/2}.
\]
If some starting state needs at least $n$ holding times to reach
absorption, then $C(T)\le\floor{(n+1)^2/4}$.
\end{theorem}

For the converse we give an exact formula on one family. Form
a list of integers $t_n,t_{n-3},\ldots,t_{n_0}$, stopping at
$n_0\in\{4,5,6\}$, by setting
\begin{equation}\label{eq:cost}
 t_n=\begin{cases}
     n-2 & 4\le n\le6,\\
     2\floor{(n-3)/2} & n\ge7 .
     \end{cases}
\end{equation}
There are $g_n=\floor{(n-1)/3}$ entries, strictly decreasing.
Let $B_n(p)$ be the sum of the first $\min(p,g_n)$ entries, with
$B_n(0)=0$. For instance the last row of Table~\ref{tab:orders}
is the list for $n=30$, taking 30 as the baseline for the first
increment.

\begin{theorem}[Exact costs on one family]\label{th:profile}
For each $n\ge4$ there is an irreducible rational transient
subgenerator $T_n$ with simple real spectrum and only one positive
entry in $-T_n\one$ such that, simultaneously for all $p\ge1$,
\begin{equation}\label{eq:profile}
                     C_p(T_n)=n+B_n(p).
\end{equation}
Coordinate starts attain each maximum. In particular,
\[
 C_1(T_n)=n+t_n<2n,\qquad
 C(T_n)=2+\floor{\frac{n^2+2n+3(n\bmod 2)}6}.
\]
The least number of starts that can force $C(T_n)$ is $g_n$,
even when we allow arbitrary initial mixtures.
\end{theorem}

It follows that the largest possible $C(T)$ in dimension $n$ has
order $n^2$. The examples in Theorem~\ref{th:profile} also meet
the additional path condition in Theorem~\ref{th:upper}. We do
not determine the optimal leading constant, even under this condition.
The entire formula \eqref{eq:profile} also holds on a nonempty
open set of matrices with \emph{all} transition and exit rates
positive, by Corollary~\ref{cor:open}. These latter examples no
longer have the long shortest path.

\subsection{What was known}

A generator that represents every law of a given generator is
called a \emph{PH-majorant}. This question goes back to
O'Cinneide~\cite{OC89}. See also He and Zhang~\cite[Section~2]{HZ07}.
For individual laws, O'Cinneide studied the connection between
real poles, bidiagonal representations and triangular
order~\cite{OC91,OC93}. He and Zhang~\cite[Theorem~5.1]{HZ07}
established existence of a common Coxian representation for
real-spectrum generators. Horv\'ath and Telek~\cite{HT} gave a
constructive proof of the PH characterization theorem. For
irreducible reversible transient dynamics the original $n$
Dirichlet rates already suffice for all starts
\cite[Theorem~1.2]{Miclo}. See also \cite[Theorem~4]{HZX}.

The question of size is distinct from existence. For one law
with three distinct real poles, \'Eltet\H{o} and Vaderna~\cite{EV}
construct triangular representations of minimal order on
specified subsets of this class. He and Zhang
\cite[Sections~5 and 7]{HZ08} studied minimal representations
of one law and discussed the need for an upper bound.
He, Zhang and Xue~\cite[Sections~4 and 5]{HZX} distinguish the
orders produced by their algorithms from the least order of a
Coxian PH-majorant. Their quadratic bound for the algorithm CA-I
assumes successful termination. In Section~\ref{sec:example}
we give a five-state generator for which CA-I reaches its failure
step. Theorem~\ref{th:upper} uses a different rule that always
terminates. The bound uses the dimension of a Markov representation.
A rational transform of degree $n$ alone does not supply that input.
For example, He and Zhang~\cite[Example~1, p.~187]{HZ08} report
order 31 for a three-dimensional representation. Its initial
row $\alpha_9$ has a negative entry, so it is not a starting
distribution on those three states.

Why maximize over mixtures? In He and Zhang's
Example~4.1~\cite{HZ09}, two laws each have acyclic order five,
but their equal mixture has order six. A chain for both must
also represent that mixture. In fact their two lists share four
mandatory factors, so merging them gives a common list of length
six. The gap in this example disappears if one compares with
the hardest mixture. In Theorem~\ref{th:profile} the ratio
$C(T_n)/C_1(T_n)$ still grows linearly with $n$ after that comparison.

\subsection{How the bounds arise}

An acyclic chain can be described by a list of rates and nonnegative
weights. The poles of the transforms force some of these rates.
The other rates are needed to make the weights nonnegative. We
first derive the list test and then give a rule for adding rates.
Each extra rate makes at least one positive coefficient zero.
If several vanish at once, we count just one of them. Sign changes
in the original coefficient rows bound the total count.

For the lower bound we attach three states at a time. The three
new states create an obstruction that can force many more than
three new phases. Four consecutive coefficients detect the
obstruction. To add the costs from different steps we separate
their time scales. The last part of the proof gives matching lists
even when each start mixes states from several scales. The groups
it may use can differ from one start to the next. In this case
the exact worst-case cost is given by a matching, as illustrated
in Figure~\ref{fig:choices}. Appendix~\ref{app:seeds} gives the
three initial matrices. Appendix~\ref{app:seven} works out a
seven-state example with explicit rational rates.

\section{Lists of rates and their coefficients}\label{sec:lists}

We use the ordered series representation of Cumani
\cite[Theorem~2 and Corollary~2.1]{Cumani} and the spectral
polynomial test of He and Zhang \cite[Sections~3--5]{HZ06}.
We record the details because we will need to keep track of strict
inequalities when the list changes.

\subsection{The list test}

We use \emph{nodes} $y_j<0$ so that a pole is itself a node.
The holding rate at stage $j$ is $-y_j$. Order the nodes as
$y_1\le\cdots\le y_N$, including repetitions, and put
\[
 P_0(z)=1,\qquad P_j(z)=\prod_{h=1}^j(z-y_h),\qquad q_j=P_j(T)b .
\]
For a rational function $R$, let $\coef R$ denote the coefficient
of $z^{-1}$ in its expansion at infinity. The resolvent expansion gives
\begin{equation}\label{eq:test}
               \coef P_j(z)G_\alpha(z)=\alpha q_j.
\end{equation}

\begin{lemma}[One list for several laws]\label{lem:lists}
The given starts admit a common acyclic representation of order at
most $N$ if and only if there is a sorted list of length at most $N$
with the following properties. Its full polynomial clears all their
denominators and, for each start $\alpha$,
$\alpha q_j\ge0$ at every prefix of degree $j$ strictly below the
length of the list.
\end{lemma}

\begin{proof}
Use $N$ for the actual length. If the denominator divides $P_N$, then
\begin{equation}\label{eq:series}
 G_\alpha(z)=\sum_{j=0}^{N-1}\frac{\alpha q_j}{P_{j+1}(z)}.
\end{equation}
Indeed, after multiplication by $P_N$ the basis polynomials have
distinct degrees from $N-1$ down to zero. Multiplying the expansion
by $P_j$ and extracting $\coef$ gives the stated coefficients.
With the required signs,
\[
                 \frac{\alpha q_j}{\prod_{h=1}^{j+1}(-y_h)}
\]
are probabilities, since evaluating \eqref{eq:series} at zero gives
sum one. Start in state $j+1$ with this probability and visit
$j,j-1,\ldots,1$ in turn before absorption. A start in state one
makes a single hold. The chain is the same for every row of weights.
\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(111,18)
  \newcommand{\stage}[2]{%
     \put(#1,6){\circle{9}}%
     \put(#1,6){\makebox(0,0){\small $#2$}}}
  \newcommand{\hold}[2]{%
     \put(#1,11){\makebox(0,0){\small $#2$}}}
  \stage{6}{N} \stage{45}{3} \stage{68}{2} \stage{91}{1}
  \put(10.5,6){\vector(1,0){10}}
  \put(25,6){\makebox(0,0){$\cdots$}}
  \put(30,6){\vector(1,0){10.5}}
  \put(49.5,6){\vector(1,0){14}}
  \put(72.5,6){\vector(1,0){14}}
  \put(95.5,6){\vector(1,0){9}}
  \put(106,6){\makebox(0,0)[l]{\small Exit}}
  \hold{15}{-y_N} \hold{56}{-y_3}
  \hold{79}{-y_2} \hold{101}{-y_1}
\end{picture}
\end{center}

Conversely, condition an acyclic chain on its path to absorption.
The holding times are independent exponentials with rates from
a sublist of the full sorted list of state rates. Products of their
transforms commute. If a rate $u$ is missing immediately after a
complete prefix and $v\le u$ is the next retained rate, use
\[
              \frac1{z+v}=\frac1{z+u}
                         +\frac{u-v}{(z+u)(z+v)} .
\]
This fills the next position in both terms and keeps the coefficients
nonnegative. Iteration puts every path into the form \eqref{eq:series}
on the same list. This includes repeated rates and early exits.
\end{proof}

\subsection{Inserting a node}

A list passing these tests will be called feasible for the indicated
rows. We also use unsorted lists as an intermediate step. Swapping
adjacent nodes $u>v$ changes only the coefficient column after the
first of them. If the preceding column is $q$, the change is
$(u-v)q$. Hence sorting preserves feasibility.

Insert $y$ in a sorted list just before $y_h$, with $y\le y_h$.
For any scalar row let $a_j$ be its old coefficients, with $a_N=0$
by denominator clearing. Then the new coefficients are
\begin{equation}\label{eq:insert}
 a'_j=\begin{cases}
       a_j & j<h,\\
       a_j+(y_j-y)a_{j-1} & h\le j\le N .
      \end{cases}
\end{equation}
The formula follows by writing $z-y=(z-y_j)+(y_j-y)$.
Inserting at the end just appends a zero. This proves positive
insertion \cite[Proposition~5.1]{HZ06}. An insertion strictly below
the final node preserves strict positivity from the first nonzero
coefficient to the last test. If a sorted list contains all required
poles and has extra nodes above the largest pole, we can delete those
trailing nodes. All retained tests stay unchanged.

\subsection{The number of mandatory nodes}

Let $D$ be the monic least common denominator of the entries of $G$
and let $d=\deg D$. A polynomial $P$ clears this vector if and only
if $P(T)b=0$. Indeed the strictly proper part of $P(z)G(z)$ is
$(zI-T)^{-1}P(T)b$. Thus $d$ is the dimension of the span of
$b,Tb,T^2b,\ldots$. Since $b=-T\one$ and $T$ is invertible, this is
also the dimension $\chi(T)$ used by Fackrell et al.%
~\cite[Section~3 and Theorem~4.1]{FHTZ}. The roots of $D$, with
multiplicity, are \emph{required nodes} for all starts together.
Other nodes are called \emph{extras}.

\begin{proposition}[Sharing the required nodes]\label{prop:union}
For $p,q\ge1$ put $E_p=C_p(T)-d$. Then
\[
 0\le E_{p+q}\le E_p+E_q,\qquad C_p(T)\le d+p(C_1(T)-d).
\]
Each $C_p(T)$ is attained by strictly positive starts, each having
denominator $D$.
\end{proposition}

\begin{proof}
The starts that lose any pole multiplicity lie in finitely many
proper affine sections of the simplex. Indeed, at each pole the
highest principal part has a nonzero vector coefficient. The start
must annihilate that vector to lower the multiplicity. Therefore
positive starts with denominator $D$ are dense and $C_1(T)\ge d$.

For a fixed length bound, simultaneous feasibility is closed under
limits of tuples of starts. Take a subsequence of constant list
length along which all mixture weights converge and all rates have
limits in $[0,\infty]$. At $z>0$ the factor $u/(z+u)$ tends to one
for an infinite rate and to zero for a zero rate. In the limiting
transform let $z\downarrow0$. Total mass one forces every prefix
containing a zero rate to have weight zero. Letting $z\to\infty$
also rules out positive weight on a prefix made entirely of infinite
rates, since there is no atom at zero. Erase the two extreme groups.
The remaining finite positive rates represent the limiting tuple.

In particular, near a maximizing tuple the minimum cannot drop.
We can choose a maximizing $(p+q)$-tuple of strictly positive starts
all having denominator $D$. Take optimal lists for the two groups.
Each contains all $d$ required nodes. Merge the lists by using the
larger multiplicity of each node as in \cite[Theorem~6]{HZX}.
By \eqref{eq:insert} the result works for both groups and has length
at most $C_p(T)+C_q(T)-d$. Iteration proves the second bound.
\end{proof}

For the family in Theorem~\ref{th:profile}, $d=n$ and for each fixed
$p$ the first $p$ counts of extra nodes in \eqref{eq:cost} are $n+O_p(1)$.
Thus $E_p/E_1\to p$ as $n\to\infty$. The factor $p$ in this general
comparison cannot be decreased uniformly.

\section{How many extra rates suffice?}\label{sec:upper}

We first prove a bound that can be read from the signs on the
required list. Write the roots of $D$ as
$\lambda_1\le\cdots\le\lambda_d<0$. These are nodes, so their
negatives are the rates. For each state $i$, form the row
\begin{equation}\label{eq:native}
 b_i,\quad [(T-\lambda_1 I)b]_i,\quad\ldots,\quad
 \left[\prod_{j=1}^{d-1}(T-\lambda_j I)b\right]_i .
\end{equation}
Delete zero entries and let $h_i$ count the runs of negative signs.
Let $r_i$ be the fewest holding times on a path from $i$ to
absorption, including the hold at the state where absorption occurs.
For example $r_i=1$ when $b_i>0$.

\begin{theorem}[A bound from the coefficient rows]\label{th:greedy}
There is a common acyclic list of length at most
\begin{equation}\label{eq:greedy}
 d+\sum_{i=1}^n\min\left\{h_i,\floor{\frac{d-r_i}{2}}\right\}.
\end{equation}
The construction uses one update of a nonnegative column per node.
\end{theorem}

\begin{proof}
Start with $q=b$. At each step let $\lambda$ be the first remaining
required node. Append the node
\begin{equation}\label{eq:contact}
          y=\min\left(\{\lambda\}\cup
                  \left\{\frac{(Tq)_i}{q_i}:q_i>0\right\}\right),
          \qquad q\longleftarrow (T-yI)q.
\end{equation}
The new column is nonnegative. At any old zero this follows from
the nonnegative off-diagonal entries. If $y=\lambda$, erase that
occurrence of $\lambda$ from the required list. Otherwise we have
added an extra node. Charge it to one index attaining the minimum.
At that index the entry of $q$ goes from strictly positive to zero.
We call this a \emph{contact}. The nodes need not be sorted during
the construction.

\paragraph{The remaining tests at a contact.}
Suppose the remaining required nodes are $u_1,\ldots,u_s$. Before
the next update, form for each state $i$ the row
\[
 v_j=\left[\prod_{l=1}^j(T-u_l I)q\right]_i
                \quad (0\le j\le s).
\]
Here $v_0=q_i$ and $v_s=0$ because the factors commute and all
required nodes occur in the product including the steps already
taken. Regard the row as $v_0,\ldots,v_{s-1}$, with $v_s$ a
terminal zero. A required step deletes $v_0$.
An extra step with $y<u_1$ replaces this row by
\begin{equation}\label{eq:suffix}
             w_j=v_{j+1}+(u_{j+1}-y)v_j,\qquad 0\le j<s .
\end{equation}
For a charged index $v_0>0$ and $w_0=0$, so $v_1<0$.
In particular $s\ge2$. The new column is nonnegative and vanishes
at $i$, so $w_1\ge0$ by the same off-diagonal sign argument.
Consequently $v_2>0$. This also rules out $s=2$.

\paragraph{Counting contacts backwards.}
An alternating sequence of nonzero signs in the new row can be
traced to an equally long alternating subsequence in the old row.
In \eqref{eq:suffix} each nonzero output sign occurs at input $j$
or $j+1$. The chosen input indices are nondecreasing, and consecutive
opposite signs cannot use the same index. For a required step the
claim just shifts indices by one.

Fix any finite run of the algorithm. If row $i$ was charged $k>0$
times, its row before the last charge starts with $+,-,+$.
Trace this subsequence backwards. At every earlier charge to $i$
the subsequence in $w$ begins with a positive sign. It cannot
start at $w_0=0$, and its first preimage cannot be $v_1<0$.
We may therefore prepend $v_0,v_1$, preserving alternation.
It follows that \eqref{eq:native} contains a subsequence
\[
                        +,-,+,\ldots,-,+
\]
of length $2k+1$. In particular $k\le h_i$.

The first $r_i-1$ entries of \eqref{eq:native} vanish, since a
product of fewer than $r_i-1$ copies of $T$ cannot reach an exit
from $i$. At degree $r_i-1$ the shortest paths give a positive
entry. This applies to every monic prefix polynomial of that degree.
In particular $r_i\le d$ by the resolvent expansion. Thus
$2k+1\le d-r_i+1$ whenever $k>0$.

The bound holds for every finite run, so the algorithm must finish.
All tested columns are nonnegative and the terminal column vanishes.
Sorting preserves the signs, and Lemma~\ref{lem:lists} gives the
claimed chain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Since $d\le n$ and $r_i\ge1$, the length in \eqref{eq:greedy} is
at most $n+n\floor{(n-1)/2}=n\ceil{n/2}$. If one $r_i$ equals $n$,
a shortest path visits every state. The remaining lengths along
it are $n,n-1,\ldots,1$, since a shortcut from any state would
shorten the original path. In this case $d=n$ and the bound is
\[
 n+\sum_{j=0}^{n-1}\floor{j/2}
      =n+\floor{(n-1)^2/4}=\floor{(n+1)^2/4}.
\]
\end{proof}

The count concerns the simultaneous algorithm. To protect a single
row, one cannot simply drop the other rows in \eqref{eq:contact}.
At its next zero the sign argument would then have no reason to hold.
The update count assumes the required roots and exact comparisons.
It gives no estimate for the precision needed to compute them.

\subsection{Real poles with unobserved complex eigenvalues}

The same proof gives a finite bound when $T$ has complex eigenvalues
which cancel from a prescribed family of laws. We include the argument
to distinguish a condition on the laws from a condition on the matrix.

\begin{corollary}\label{cor:hidden}
Let $\mathcal A$ be a nonempty family of starts, possibly infinite,
whose transforms have only real poles. Let $d$ be the degree of their
least common denominator and let $U$ be the span of $\alpha T^j$
for $\alpha\in\mathcal A$, $j\ge0$. If $u=\dim U$, a common
acyclic chain of length at most
\[
                       d+\binom{n}{u-1}\floor{(d-1)/2}
\]
suffices for these starts.
\end{corollary}

\begin{proof}
The cone $K$ of nonnegative rows in $U$ spans $U$. Indeed it contains
$\alpha\exp(tT)$ for $t\ge0$, whose derivatives at zero span $U$.
Its section by the equation that the coordinates sum to one is a
compact polytope. Each vertex is specified by $u-1$ independent
active coordinate constraints in that section. Hence there are at
most $\binom{n}{u-1}$ vertices.

For the common denominator $D$, the expansion at infinity gives
$\alpha T^jD(T)b=0$ for every $\alpha\in\mathcal A$ and $j\ge0$.
Thus $D(T)b$ vanishes as a functional on $U$. In the algorithm
replace the coordinate tests by evaluations on the vertices.
If $q$ is nonnegative on $K$ and $wq=0$ at one vertex, then
$wTq\ge0$ by differentiating $w\exp(tT)q\ge0$ at zero from the
right. This supplies both zero-entry arguments in the proof of
Theorem~\ref{th:greedy}. Every remaining row ends in a zero as
before, so at most $\floor{(d-1)/2}$ contacts occur per vertex.
The resulting list works on $K$ by linearity and hence on all
the prescribed starts.
\end{proof}

\section{A five-state obstruction to CA-I}\label{sec:example}

He, Zhang and Xue~\cite[Sections~4 and 5]{HZX} describe the following
step in their algorithm CA-I. Test the list of all eigenvalues,
with multiplicity. We use ascending eigenvalues, equivalently
descending positive rates $x_i$, as in their Theorem~5. Their
column $p_{j+1}$ equals $q_j/(x_1\cdots x_{j+1})$, so their
equation (2) selects precisely the rows with a negative coefficient.
If there are such rows, take
the principal block on those rows. If that block has a nonreal
eigenvalue, CA-I stops unsuccessfully. The authors report successful
experiments and ask about the validity of the algorithm.
Here is a case that reaches the failure step immediately.

\begin{proposition}\label{prop:five}
The irreducible subgenerator
\[
 T=\begin{pmatrix}
 -8&1&0&7&0\\
 0&-6&1&0&0\\
 9&0&-11&2&0\\
 0&0&0&-1&1\\
 2&0&0&0&-2
 \end{pmatrix}
\]
has simple real spectrum and $C(T)=C_1(T)=7$, but CA-I fails.
\end{proposition}

\begin{proof}
Only state two has a direct exit, at rate five. The determinant
of $zI-T$ is
\[
              z^5+28z^4+279z^3+1161z^2+1723z+110 .
\]
Write $x_1>\cdots>x_5$ for the negatives of its roots. The polynomial
changes sign at the negatives of the endpoints of each interval
\[
 (9.86,9.87),\ (9.52,9.53),\ (5.11,5.12),\ (3.42,3.43),\
 (0.06,0.07).
\]
The following table gives the signs from \eqref{eq:test}, in order
starting at degree zero. Each extra rate of six goes between $x_2$
and $x_3$.

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
State & Original list & One extra six & Two extra sixes\\
\midrule
1 & \(0{+}{+}{-}{+}\) & \(0{+}{+}{+}{+}{+}\) & \(0{+}{+}{+}{+}{+}{+}\)\\
2 & \({+}{+}{+}{-}{+}\) & \({+}{+}{+}{+}{-}{+}\) & \({+}{+}{+}{+}{+}{+}{+}\)\\
3 & \(00{+}{-}{+}\) & \(00{+}{+}{+}{+}\) & \(00{+}{+}{+}{+}{+}\)\\
4 & \(000{+}{+}\) & \(000{+}{+}{+}\) & \(000{+}{+}{+}{+}\)\\
5 & \(00{+}{+}{+}\) & \(00{+}{+}{+}{+}\) & \(00{+}{+}{+}{+}{+}\)\\
\bottomrule
\end{tabular}
\end{center}

Thus the principal block for CA-I consists of the first three states.
Its characteristic polynomial $z^3+25z^2+202z+519$ has discriminant
$-279$. The final column of the table gives a common list of length
seven.

To see why six states cannot suffice, use just the second start. Its
transform has numerator $5(z+11)(z^3+11z^2+26z+2)$, which does not
vanish at any of the five roots. Write $a_j=(q_j)_2/5$ for the original
list. Then
\[
        -3.04<a_3<-3.03,\qquad 3.41<a_4<3.42.
\]
To alter $a_3$ a single extra rate $u$ must exceed $x_3>5$.
The new degree-four coefficient divided by five would be
\[
                  a_4+(u-x_4)a_3<3.42-(5-3.43)3.03<0.
\]
This excludes every such list. For reproducibility, all signs and
intervals here follow by bisecting the five starting intervals
32 times and applying the recurrence $q\mapsto(T+xI)q$ with
rational interval endpoints. The calculation is in
\texttt{checks/five.py}.
\end{proof}

\section{Adding three states at a time}\label{sec:construction}

We construct the family of Theorem~\ref{th:profile} in groups.
The initial group has four, five or six states. Each new group
has three states on a faster time scale than all the earlier ones.
The group added at size $n$ has cost $t_n$ from \eqref{eq:cost}.
The cost counts extra stages, beyond the $n$ true poles.

Suppose that different jobs can enter different parts of a service
system. For each start $i$, let $\mathcal S_i$ be a nonempty set
of groups. The start can mix states in these groups in any proportions.
Draw an edge from $i$ to each group in $\mathcal S_i$. A
\emph{matching} chooses edges so that no two use the same start
or the same group. Write $M$ for the largest sum of costs of the
matched groups. A start or group may go unmatched.

\begin{theorem}[Different restrictions on each start]\label{th:groups}
The matrices $T_n$ can be chosen so that for every $p\ge1$ and
every choice of $\mathcal S_1,\ldots,\mathcal S_p$,
\[
 \max_{\alpha_1,\ldots,\alpha_p} L_{T_n}(\alpha_1,\ldots,\alpha_p)
                  =n+M ,
\]
where $\alpha_i$ is supported on the states in $\mathcal S_i$.
There is one designated state in each group. To attain the maximum,
take a matching of weight $M$ and start each matched row at the
designated state in its group. The other rows can start anywhere
allowed.
\end{theorem}

When all starts have the same choices, $M$ is the sum of the $p$
largest available costs, or of all the costs if there are fewer
than $p$. This gives \eqref{eq:profile} when every group is allowed.
With different choices, allowing one more group for a single
start can change the answer from 80 to 100, as in
Figure~\ref{fig:choices}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(132,41)
\newcommand{\choices}{%
  \put(7,38){\makebox(0,0){\small Start}}
  \put(47,38){\makebox(0,0){\small Group cost}}
  \put(7,30){\makebox(0,0){$A$}}
  \put(7,18){\makebox(0,0){$B$}}
  \put(7,10){\makebox(0,0){$C$}}
  \put(47,34){\makebox(0,0){$24$}}
  \put(47,26){\makebox(0,0){$26$}}
  \put(47,18){\makebox(0,0){$20$}}
  \put(47,10){\makebox(0,0){$4$}}
  \thinlines
  \put(15,30){\line(6,1){24}}
  \put(15,30){\line(6,-1){24}}
  \put(15,18){\line(1,0){24}}
  \put(15,18){\line(3,-1){24}}
  \put(15,10){\line(3,1){24}}
  \put(15,10){\line(1,0){24}}}
\put(3,0){\begin{picture}(54,41)
  \choices
  \thicklines
  \put(15,30){\line(6,-1){24}}
  \put(15,18){\line(1,0){24}}
  \put(15,10){\line(1,0){24}}
  \put(27,2){\makebox(0,0){\small $30+26+20+4=80$}}
\end{picture}}
\put(75,0){\begin{picture}(54,41)
  \choices
  \thicklines
  \put(15,30){\line(6,1){24}}
  \put(15,18){\line(3,1){24}}
  \put(15,10){\line(3,1){24}}
  \put(27,2){\makebox(0,0){\small $30+24+26+20=100$}}
\end{picture}}
\end{picture}
\caption{Three starts on the chain of Table~\ref{tab:orders}.
Lines give the allowed groups. Thick lines show a maximum weight
matching. On the left only $A$ can use either of the two most
expensive groups. Allowing $B$ to use 26 lets $A$ take 24 and
$C$ take 20. The matched costs replace 4 by 24, increasing
the order from 80 to 100.}
\label{fig:choices}
\end{figure}

\subsection{Working before normalization}

In the construction we number coordinates from zero, so that a
coordinate's index is the first degree at which it can contribute.
Let $e_i$ denote the corresponding unit column. We use an irreducible
matrix $H$ with nonnegative off-diagonal entries and simple negative
eigenvalues. The first subdiagonal is positive and all entries below
it vanish. Put
\[
        G_H(z)=(zI-H)^{-1}e_0,\qquad
        h=G_H(0),\qquad S=\diag(h).
\]
Each $h_i>0$, by integrating the nonnegative semigroup and using
irreducibility. Then $T=S^{-1}HS$ is a transient subgenerator and
$-T\one=S^{-1}e_0$. Its transform column is $S^{-1}G_H$.
Thus we may prove sign assertions for arbitrary nonnegative rows
acting on $G_H$. Positive diagonal rescaling and normalization of
a nonzero row preserve its support and all these signs. Rational
matrices $H$ give rational subgenerators.

Let $D_H(z)=\det(zI-H)$. Write $(G_H)_i=N_i/D_H$ without cancelling
factors. In size $n$ the polynomial $N_i$ has degree $n-1-i$ and
positive leading coefficient. In fact $(H^j e_0)_i$ first becomes
nonzero at $j=i$, when it is the product of the first $i$
subdiagonal entries. In particular the last transform has constant
positive numerator and needs exactly the $n$ true nodes, the roots
of $D_H$. This last-coordinate law is the familiar passage time
along a skip-free chain~\cite{BS,Fill}. The extra costs will come
from other coordinates.

\subsection{The attachment}

Suppose the previous matrix $B$ has size $m\ge4$, determinant
$R_0(z)=\det(zI-B)$ and last transform $\kappa/R_0(z)$.
Put $n=m+3$ and choose a small rational $\delta>0$. Use the constants
\[
 c=\tfrac12,\qquad \tau=\delta^{m+1},\qquad a=\tau/4,\qquad
 k=\begin{cases}1&m\text{ even},\\0&m\text{ odd}.\end{cases}
\]
Prepend a group of three, called the head, by taking
\begin{equation}\label{eq:attachment}
 H=\begin{pmatrix}
 A & (\delta^2/\kappa)\,e_k e_{m-1}\T\\
 e_0 e_2\T & \delta B
 \end{pmatrix},\qquad
 A=\begin{pmatrix}
 -c&0&a\\
 1&-1&0\\
 0&1&-1
 \end{pmatrix}.
\end{equation}
The two rectangular blocks each have a single nonzero entry.
The bottom left one passes the third head coordinate to the first
old coordinate in column multiplication. The top right one returns
the last old coordinate to the head. This preserves irreducibility,
the positive subdiagonal and the zeros below it.

Write
\[
 \begin{split}
 R(z)&=\delta^m R_0(z/\delta),\qquad
 Q_0(z)=(z+1)^2(z+c),\qquad Q(z)=Q_0(z)-a,\\
 P(z)&=\begin{cases}z+c&m\text{ even},\\1&m\text{ odd}.\end{cases}
 \end{split}
\]
Let $D$ denote $D_H$ at this step. Block elimination gives
\begin{align}
 D&=QR-\tau P,\label{eq:det}\\
 (G_H)_2&=R/D,\qquad (G_H)_1=(z+1)R/D,\notag\\
 (G_H)_0&=\big((z+1)^2R-\one_{\{m\ {\rm even}\}}\tau\big)/D,\notag\\
 (G_H)_{3+i}&=\delta^{m-1}N_i(z/\delta)/D
                               \quad(0\le i<m),\label{eq:oldres}
\end{align}
where the $N_i$ are the old numerator polynomials for $B$.
Indeed, writing $g=(G_H)_2$, the old coordinates are
$(zI-\delta B)^{-1}e_0g$. Their last entry is
$\kappa\delta^{m-1}g/R$. The feedback therefore adds $\tau g/R$
to head equation $k$, giving the formulas above. Equivalently,
the Schur complement has determinant $Q-\tau P/R$.
In particular the new last numerator is $\kappa\delta^{m-1}$.

\begin{lemma}[Two sets of roots]\label{lem:roots}
For all sufficiently small $\delta$, the roots of $D$ are simple
and negative. Three fast roots tend to $-1,-1,-c$. The other roots
are $s_i=\delta x_i$ with $x_i\to\mu_i$, where
$\mu_1<\cdots<\mu_m$ are the old roots of $R_0$.
The cubic $Q$ has a single real root $\rho>-c$. The number of
true roots below $\rho$ is two for even $m$ and three for odd $m$.
\end{lemma}

\begin{proof}
At $z=-1$,
$D(-1)/\tau\to-(-1)^m/4-P(-1)$, positive for even $m$ and
negative for odd $m$. At $-9/8$ and $-7/8$ the signs are opposite
to that at $-1$. There is another sign change between $-5/8$
and $-3/8$. On bounded $x$ intervals,
$\delta^{-m}D(\delta x)\to cR_0(x)$ uniformly. Small disjoint
intervals about the old roots give the other $m$ sign changes.
These account for the full degree, and convergence follows from
the limiting polynomials.

The polynomial $Q_0$ is nonpositive up to $-c$ and strictly increasing
thereafter. Thus $Q$ has one real root $\rho$, which tends to $-c$
from the right. Since $D(\rho)=-\tau P(\rho)<0$, comparison with
the sign $(-1)^{m+1}$ at $-5/8$ places the third fast root above
$\rho$ for even $m$ and below it for odd $m$.
\end{proof}

Designate coordinate zero in the initial group, and in each new head
designate coordinate zero for even $m$ and coordinate two for odd
$m$. At every root $r$ of $D$ the residue for the new designated
coordinate is
\begin{equation}\label{eq:chosen}
             \frac{\tau}{Q(r)D'(r)}
             \begin{cases}a&m\text{ even},\\ 1&m\text{ odd}.\end{cases}
\end{equation}
This follows by substituting $R(r)=\tau P(r)/Q(r)$ in
\eqref{eq:det} and the formulas below it. In particular this
coordinate sees every pole. An old designated coordinate that
saw all its old poles also sees every new one. Its numerator
in \eqref{eq:oldres} is nonzero at the slow poles by continuity,
and at the fast ones because $r/\delta\to-\infty$.
Appendix~\ref{app:seeds} verifies the initial case.

\section{Why the extra rates add up}\label{sec:lower}

Two facts make the construction work. The new designated coordinate
forces many extra nodes on the fast scale. After we remove that scale,
any list serving old starts must still solve the old problem.

\subsection{Four tests for a cubic}

\begin{lemma}[The cut at $\rho$]\label{lem:cut}
Every feasible sorted list for the designated head coordinate
has at least $t_n=2\floor{m/2}$ extra nodes at or below $\rho$.
\end{lemma}

\begin{proof}
Mark one copy of each true root, all of which are required by
\eqref{eq:chosen}. Cut the list just after all nodes at or below
$\rho$, including any ties. Let $E$ be the product of $z-y$ over
extras up to the cut. Let $L$ be the monic product over the remaining
true roots. By Lemma~\ref{lem:roots} its degree is
\[
             M=\begin{cases}m+1&m\text{ even},\\m&m\text{ odd}.\end{cases}
\]
In both cases $M\ge5$ and $t_n=M-1$.

Multiply the transform by the prefix at the cut. By \eqref{eq:chosen}
its strictly proper part, up to a positive constant, is
\begin{equation}\label{eq:cut}
           F(z)=\sum_{L(r)=0}\frac{E(r)}{Q(r)L'(r)(z-r)} .
\end{equation}
The factors for the removed true roots have canceled out of the
residues. Suppose $\deg E\le M-2$. Then $QF-E/L$ has no finite pole
and is a polynomial. In particular
\[
                       \coef QF=\coef E/L=0 .
\]

Let $u,v,w$ be the next three nodes, all strictly above $\rho$.
The four polynomials
\[
         1,\qquad z-u,\qquad (z-u)(z-v),\qquad (z-u)(z-v)(z-w)
\]
give four further tests, starting with the test at the cut itself.
For each such $P$, feasibility means $\coef PF\ge0$. The expansion
of $Q$ in this basis has four strictly positive coefficients.
Indeed $Q$ and its first three derivatives are positive to the right
of $\rho$, so all the corresponding divided differences are positive,
also at repeated nodes. Their positive combination $\coef QF$ is zero.
All four tests must therefore vanish.

By triangularity the first four terms of $F$ at infinity vanish,
so $F=O(z^{-5})$. The polynomial $QF-E/L$ now tends to zero and
is identically zero. Evaluate at either nonreal root of $Q$.
The left side of $QF=E/L$ vanishes there, and the right side is
nonzero because $E$ and $L$ have only real roots. This contradiction
proves the lemma.
\end{proof}

All eigenvalues of the new matrix are real. The nonreal pair used
in the proof belongs to the isolated head, before the return from
the old block is connected.

\subsection{Removing a fast scale}

\begin{lemma}\label{lem:remove}
Fix a nonempty collection of old designated coordinates requiring
at least $K$ phases together in the old system. For sufficiently
small $\delta$ they require at least $K+3$ in the new system.
Including the designated head coordinate raises this lower bound
to $K+3+t_n$.
\end{lemma}

\begin{proof}
Suppose shorter lists exist along a sequence $\delta\downarrow0$.
All true roots are visible. Delete any trailing extras above
the largest true root. Pass to a subsequence of fixed length and
fixed positions of marked true roots. After division by $\delta$
each node has a limit in $[-\infty,0]$, passing to another
subsequence. The limits that are finite are strictly negative, since
even the largest node divided by $\delta$ tends to $\mu_m<0$.

In the sorted list, nodes going to $-\infty$ in these units form
an initial segment. It contains the three fast true roots. When
we include the head coordinate it also contains at least $t_n$
extras by Lemma~\ref{lem:cut}. Thus fewer than $K$ nodes have finite
limits. They include all $m$ old roots in the limit.

Let $E_\delta$ be the product over the extras in the initial segment,
in the original units. Put $L_\delta(x)=\prod_{l=1}^m(x-x_l)$.
Let $V_{j,\delta}(x)$ be the product over the first $j$ nodes of
the remaining list in the divided units. Test old row $i$ after
the initial segment and these $j$ further nodes. Upon division by
the positive number $E_\delta(0)\delta^j$, its coefficient is
\begin{equation}\label{eq:remove}
 [x^{-1}]\,V_{j,\delta}(x)
       \frac{E_\delta(\delta x)}{E_\delta(0)}
       \frac{N_i(x)}{L_\delta(x)} .
\end{equation}
To see this, cancel the three fast factors in \eqref{eq:oldres},
set $z=\delta x$ and use
$[x^{-1}]f(\delta x)=\delta^{-1}[z^{-1}]f(z)$.

Every factor in $E_\delta(\delta x)/E_\delta(0)$ tends coefficientwise
to one, even for an extra node that tends to zero more slowly than
$\delta$. Extraction in \eqref{eq:remove} is continuous in the
coefficients by polynomial division with a monic denominator of
fixed degree. Thus every prefix test on the finite limiting list
is nonnegative for the chosen old coordinates. The list clears
their denominators. This contradicts the old lower bound $K$.
\end{proof}

The initial group alone forces $n_0+t_{n_0}$ phases from its
designated state by Appendix~\ref{app:seeds}. For any nonempty
selection of groups, induction now gives a lower bound of $n$
plus the sum of their costs for their designated states. When the
new head is the only selected group, use Lemma~\ref{lem:cut} and
visibility of all $n$ poles directly.

Given a matching of weight $M$, take the designated starts of
its matched groups. They force $n+M$ states together. The
unmatched rows cannot reduce this number, proving the lower
half of Theorem~\ref{th:groups}. Only the set of matched groups
matters for this argument. There are finitely many such sets,
independently of the number of rows.

\section{How to lift lists from the old matrix}\label{sec:transfer}

To prove the matching upper bound, we must handle a start that
puts an arbitrarily small amount of mass on a new group. A separate
list for each coordinate would overcount such a start. The next
two sections construct a finite choice of lists for each matrix.
The choice may depend on the weights. The matrix and its time scales
are fixed before the weights are specified.

\subsection{The induction statements}

For a matrix $H$ of size $n$ we continue to use zero-based coordinates.
Call a list \emph{strict for a row} $w\ge0$ with margin $\eta>0$ if
it contains all true poles, all extras are strictly below the largest
pole, and at every tested degree $j$,
\begin{equation}\label{eq:margin}
             wP_j(H)e_0\ \ge\ \eta\sum_{0\le i\le j}w_i .
\end{equation}
Sums over coordinates always stop at the last available index.
Only weights that can have reached the exit by this degree occur
on the right. All lists used for a fixed matrix will be drawn from
a finite collection, with one positive margin for the indicated
choices of rows. The margin can depend on the matrix.
We prove the following properties together.

\begin{enumerate}
\item For every family of allowed sets $\mathcal S_i$ and rows
supported as in Theorem~\ref{th:groups}, one can choose a list
strict for all the rows with at most $M$ extras. The same finite
collection of lists works for all family sizes.
\item A single row supported on indices at least $r$, $0\le r<n$,
can use a strict list of length at most
\begin{equation}\label{eq:scalar}
                U(n,r)=\min\{n+t_n,\ 2n-1-r\}.
\end{equation}
\item On the list of true poles alone, every reachable entry
$(P_j(H)e_0)_i$, $i\le j$, is strictly positive through degree
$1+(n\bmod 2)$.
\end{enumerate}

We call the third condition the initial sign condition.
Appendix~\ref{app:seeds} proves all three properties at sizes
four, five and six. In these sizes there is only one group, so
a single list strict for every coordinate gives the first property.

Inserting finitely many fixed extras strictly below the final pole
preserves \eqref{eq:margin}, possibly with a smaller margin.
By \eqref{eq:insert} every previously tested degree keeps at least
its old value. At the new last test, the old last coefficient is
multiplied by the distance from the inserted node to the final pole.
At that degree all coordinates already occur on the right of
\eqref{eq:margin}. Sorting adjacent inversions likewise preserves
the bound.

\subsection{Fast extras}

Return to the step $n=m+3$ in \eqref{eq:attachment}. Write
$t=t_n$, an even integer at least four, and $\gamma=3/4$.
Every new list starts with all three true fast poles and $h$
additional fast nodes, followed by slow nodes. The product $E$
of the extra fast factors will be one of
\begin{equation}\label{eq:options}
 (z+\gamma)^h\quad (h\ge0),\qquad
 E_h(z)=Q_0(z)(z+\gamma)^{h-3}\quad (3\le h\le m-1),\qquad E_*(z).
\end{equation}
Only finitely many $h$ will be used. The first choice includes the
empty product. The second matches the cubic up to the small constant
$a$. The last one will protect the head even when there is almost
no mass on old states.

\begin{lemma}\label{lem:sharp}
There is a monic polynomial $E_*$ of degree $t$ with all roots
strictly below $-c$ such that the Taylor coefficients of $E_*/Q_0$
at zero are strictly positive through degree $m-1$.
\end{lemma}

\begin{proof}
Set $l=t-4$, $j_0=t-2$,
$\beta=4(j_0+1-5/8-4l)$ and $\omega=3/2^{j_0}$.
For a small positive parameter $\theta$ take
\begin{equation}\label{eq:sharp}
\begin{split}
 E_*(z)={}&(z+1-\theta)(z+1+2\theta)
              (z+1+2\theta+\beta\theta^2)\\
          &{}\cdot(z+c+\omega\theta^3)(z+\gamma)^l .
\end{split}
\end{equation}
At $\theta=0$ the quotient is $(z+1)(z+\gamma)^l$, so the coefficients
up to degree $t-3$ stay positive. For the next three, write the
proper part of the quotient as
\[
             \frac{A_1}{(z+1)^2}+\frac{A_2}{z+1}+\frac{A_3}{z+c}.
\]
With $J=4\theta^3(1/4)^l$, evaluation at $-1$ and $-c$ gives
\[
 \frac{A_1}{J}\to-1,\qquad
 \frac{A_2}{A_1}=\frac{E_*'(-1)}{E_*(-1)}-\frac1{c-1}
            \to-\frac{\beta}{4}-4l,\qquad
 \frac{A_3}{J}\to\frac{\omega}{8}.
\]
For the middle limit, the first three factors contribute
$-1/\theta+1/(2\theta)+1/(2\theta+\beta\theta^2)\to-\beta/4$.
For $k\ge j_0$ the polynomial part contributes zero, so
\[
 \frac{[z^k](E_*/Q_0)}{J}\ \longrightarrow\
 (-1)^k\left[-(k+1)+\frac{\beta}{4}+4l+\frac{\omega}{8}2^{k+1}\right].
\]
The three values starting at $j_0$ are $1/8,1/8,3/8$.
Since $m-1\le t$, these suffice. Fix $\theta$ small enough for all
these signs and for the root locations before choosing $\delta$.
\end{proof}

\subsection{Tests before the last fast factor}

For these tests use the following order before sorting. Take the
two fast roots near $-1$, then the factors of $E$, then the fast
root near $-c$. For $E_h$ put its factor $z+c$ last among the
extras. At degrees zero and one the reachable entries are positive.
After two factors the head column tends to
\[
                 \big((1-c)^2,\,1-c,\,1\big)\T ,
\]
which is an eigenvector of the limiting head matrix for $-c$.
Further factors with roots strictly below $-c$ preserve strict
positivity in the limit. In particular the initial sign condition
holds for the new matrix on its true list.

The one delicate step is the factor $z+c$ in $E_h$. At the
prefix ending there, commute factors to use the exact identity
\begin{equation}\label{eq:identity}
        (H+I)^2(H+cI)e_0=a e_0+e_3 .
\end{equation}
Indeed, the three successive columns are $e_1,e_2,a e_0+e_3$.
There are $h-1<m$ other factors in this prefix. Starting at $e_3$
requires $m$ steps to return to the head through the last old
coordinate. Thus the head is exactly $a$ times the head obtained
from $e_0$ with the remaining factors. That column is strictly
positive there by the preceding limit.

For the old coordinates keep the original order of multiplication.
Each fast node $y$ makes $\delta B-yI$ nonnegative with positive
diagonal for small $\delta$. The incoming third head coordinate is
nonnegative, and each old coordinate becomes strictly positive
as soon as its index is reached. This proves \eqref{eq:margin}
for all tests before completing the fast factors, at fixed small
$\delta$, by taking a minimum over finitely many positive entries.
Sorting can be left until the entire list has been checked.

\subsection{Transporting the slow list}

Mark one occurrence of each true pole $\mu_l$ on a given old list.
Replace these poles by the $x_l=s_l/\delta$ of Lemma~\ref{lem:roots},
keep its extras in the old units, sort, then multiply all nodes by
$\delta$. Because the old collection is finite and its extras
are strictly below $\mu_m$, the last slow node is the largest true
pole for small $\delta$. Ties in the old list are harmless since
sorting is continuous in the entries. Denote the first $j$ slow
factors by $S_j(z)=\delta^j P_{j,\delta}(z/\delta)$, where
$P_{j,\delta}\to P_j$ for the old prefix polynomial $P_j$.

Write a row on the new system as $(u_0,u_1,u_2,v_0,\ldots,v_{m-1})$.
After the fast factors and $j$ slow factors, the coefficient has
the form
\begin{equation}\label{eq:split}
                   T_j+\sum_{i=0}^{m-1} v_i F_{ij}.
\end{equation}
Here $T_j$ is the combined head contribution and $F_{ij}$ is the
contribution of unit mass at old coordinate $i$.
The index $j$ ranges from zero to one less than the slow list length.
In the rest of the proof $c_1,C_2$ denote positive bounds that may
vary between occurrences. They are independent of the weights and
of sufficiently small $\delta$ over the finite choices under discussion.

\begin{lemma}[Old coordinates]\label{lem:old}
For $h=\deg E$ one has
\begin{align}
 |F_{ij}|&\le C_2\delta^{\max(i,j)},&
 F_{ij}&=0\quad\text{if }i>j+h,\label{eq:oldabs}\\
 F_{ij}&\ge c_1\delta^i\quad\text{if }j\le i\le j+h .\notag
\end{align}
If the old list is strict with a common margin for a given row $v$,
then
\begin{equation}\label{eq:oldprotect}
 \sum_i v_i F_{ij}\ \ge\
 c_1\delta^j\sum_{i\le j}v_i+
 c_1\sum_{j<i\le j+h} v_i\delta^i .
\end{equation}
\end{lemma}

\begin{proof}
Cancel the fast true factors in \eqref{eq:oldres}. With
$L_\delta(x)=\prod_l(x-x_l)$, the sum of the remaining residues is
\begin{equation}\label{eq:oldsum}
 F_{ij}=\delta^j\sum_{l=1}^m
       \frac{E(\delta x_l)N_i(x_l)P_{j,\delta}(x_l)}
            {L_\delta'(x_l)} .
\end{equation}
The sum of $A(x_l)/L_\delta'(x_l)$ is zero for a polynomial $A$
of degree below $m-1$, and is its leading coefficient at degree
$m-1$, by Lagrange interpolation. Here $\deg N_i=m-1-i$.
For $j<i$ the first term of $E(\delta x)$ that can contribute
has degree $i-j$ in $x$. If it is present its coefficient is a
positive multiple of $\delta^{i-j}$, and the leading coefficient
of $N_i$ is positive. Higher terms are smaller by at least one
power of $\delta$. If there is no such term the sum vanishes.

For $i\le j$, the limit of $F_{ij}/\delta^j$ is
$E(0)(P_j(B)e_0)_i$ by \eqref{eq:oldsum}. The error in the weighted
sum over $i\le j$ is bounded by $o(1)\delta^j\sum_{i\le j}v_i$.
The other coordinates are zero in the old degree-$j$ test.
Thus \eqref{eq:margin} gives the first term of \eqref{eq:oldprotect}.
The second comes from the positive leading terms just computed.
\end{proof}

We sometimes add $d$ copies of a node $-A$ at the start of the
old list, in old units, with $A$ sufficiently large. This gives
two useful additional conclusions for $i\le j$.
\begin{equation}\label{eq:padding}
 F_{ij}\ge c_1\delta^j\quad\text{if}\quad
 \begin{cases}
  j-i\le d &\text{on any such list},\\
  j\le d+1+(m\bmod 2)&\text{on the augmented true list}.
 \end{cases}
\end{equation}
Indeed, if $j\le d$ use $(B+AI)^j e_0$. Otherwise expand
$(B+AI)^d P_{j-d}(B)e_0$ in powers of $A$, where $P_{j-d}$ is
from the unaugmented list. For $0\le j-i\le d$ the highest
nonzero power in row $i$ is $A^{j-i}$ with a positive binomial
multiple of the shortest-path weight. For the second case start
with the true prefix of degree $j-d$, using the initial sign
condition. Each of the $d$ applications of $B+AI$ preserves
positive entries through its diagonal and reaches the next coordinate
through its positive subdiagonal. Apply the limit in the proof of
Lemma~\ref{lem:old}.
Only finite choices are needed, so fix one $A$ large enough for
all of them.

\subsection{The three head coordinates}

The head weights enter at the scale
\[
 X=\begin{cases}
  \tau(a u_0+u_1+u_2) & m\text{ even},\\
  \tau(u_0+u_1+u_2) & m\text{ odd}.
 \end{cases}
\]
The extra factor $a$ for the first coordinate in even size is
essential. Set $b_j=\delta^{\max(0,j-m+1)}$.

\begin{lemma}[Head estimates]\label{lem:head}
For each of the choices in \eqref{eq:options},
\begin{equation}\label{eq:head}
 |T_j|\le C_2X\quad (j\le m-2),\qquad
 T_j\ge c_1 X b_j\quad (j\ge m-1).
\end{equation}
For $E=E_*$ one has, at every test,
\begin{equation}\label{eq:allhead}
             T_j\ge c_1X b_j,\qquad
             F_{m-1,j}\ge c_1 \delta^{m-1}b_j .
\end{equation}
For $E=E_h$ the possible negative part satisfies
\begin{equation}\label{eq:matched}
                          T_j\ge-C_2 X\delta^{j+2}.
\end{equation}
\end{lemma}

\begin{proof}
Let $L(z)=\prod_{l=1}^m(z-s_l)$. At a true pole $r$ the formulas
following \eqref{eq:det} and the relation $Q(r)R(r)=\tau P(r)$
give the three head numerators. After division by $\tau$, and by
$a$ as well for the first entry when $m$ is even, they are the
following polynomials evaluated at $r$ and divided by $Q(r)$.
\[
 \begin{array}{c|ccc}
 &0&1&2\\ \hline
 m\text{ even}&1&(z+1)(z+c)&z+c\\
 m\text{ odd}&(z+1)^2&z+1&1 .
 \end{array}
\]
If $X=0$, the head contributes zero. Otherwise some convex
combination $V$ of the indicated three polynomials gives
\begin{equation}\label{eq:headsum}
              T_j=X\sum_{l=1}^m
              \frac{E(s_l)V(s_l)S_j(s_l)}{Q(s_l)L'(s_l)} .
\end{equation}
All $V(0)$ are bounded away from zero.

The sum in \eqref{eq:headsum} is a divided difference of order
$m-1$ of $EVS_j/Q$ on the slow roots. For fixed $j$, the functions
and their derivatives through this order converge near zero to
those of $EVz^j/Q_0$, uniformly over the choices of $V$.
Indeed $Q_0(0)=c>0$ and all the slow nodes tend to zero.
By the mean value formula for divided differences, the sum equals
\[
                    [z^{m-1}]\frac{E(z)V(z)z^j}{Q_0(z)}+o(1).
\]
Here the coefficient is a Taylor coefficient at zero. This proves
the upper estimate for $j\le m-2$. With $E_*$ the displayed
coefficient is strictly positive for $0\le j\le m-1$, by
Lemma~\ref{lem:sharp} and the nonnegative coefficients of $V$.

For $j\ge m-1$ rescale $s_l=\delta x_l$ in \eqref{eq:headsum} and
divide by $X\delta^{j-m+1}$. The result is
\[
       \frac{E(0)V(0)}{c}\,[x^{-1}]\frac{P_j(x)}{R_0(x)}+o(1).
\]
The coefficient is positive. On the true list the transfer $1/R_0$
has just its final coefficient positive, at degree $m-1$.
Insertion strictly below the final pole keeps it positive from
that degree to the new last test. This proves \eqref{eq:head}.
The terminal old coordinate has the same property with numerator
$\kappa$. For $E_*$, whose degree $t$ is at least $m-1$,
Lemma~\ref{lem:old} covers its earlier tests as well.
This gives \eqref{eq:allhead}.

Finally, for the matching choice,
\[
           \frac{E_h V}{Q}
            =(z+\gamma)^{h-3} V(z)\left(1+\frac aQ\right).
\]
The polynomial term contributes nonnegatively. Cancel from
$S_j/L$ the true factors already used. All remaining factors
of the numerator have nonnegative derivatives of every order,
including order zero, on the interval of the remaining true
roots. For the slow extras this follows from sorting. The
remaining roots lie in $[-1/4,0]$ for small $\delta$. Each
linear factor in the table and $z+\gamma$ is positive there,
so $(z+\gamma)^{h-3}V$ has the required signs.
Thus the divided difference on the remaining roots is
nonnegative, also when only one remains. For the term with $a/Q$,
rescale in \eqref{eq:headsum}. The bound is
$C_2 X a\delta^{j-m+1}\le C_2 X\delta^{j+2}$ since
$a=\delta^{m+1}/4$ and the $x_l$ stay separated.
\end{proof}

\section{Choosing lists for arbitrary mixtures}\label{sec:mix}

The lower bound used only designated states. To see why mixtures
cannot be worse, first consider one row. If its head dominates,
we can spend all $t=t_n$ extras there. If the old coordinates
dominate, a shorter list for a row supported late in the old
system leaves room for fast extras. We need the estimates to hold
even when the row itself varies with $\delta$.

For the one-row argument we keep the terminal old weight
$v_{m-1}$ separate. In addition
to $X$ from Lemma~\ref{lem:head}, put
\[
  U_0=\max_{i\le m-2}v_i,\qquad
  W=\max_{i\le m-2}v_i\delta^i,\qquad Z=X+v_{m-1}\delta^{m-1}.
\]
Thus $U_0$ measures the largest nonterminal old weight, while $W$
accounts for the degree at which it first contributes. All estimates
are homogeneous in the row. To see why the estimates are uniform,
write $s>0$ for the least coefficient of the three $u_i$ in $X$.
Then
\[
  \sum_{i=0}^2 u_i+\sum_{i=0}^{m-1}v_i
  \le Z\big(s^{-1}+\delta^{1-m}\big)
       + W\sum_{i=0}^{m-2}\delta^{-i}.
\]
Thus at fixed $\delta>0$, $W+Z$ controls the total mass even if
some coordinates tend to zero. All constants in the preceding
estimates can be fixed over the finite possible
old lists, their mergers and augmentations, and the choices
\eqref{eq:options}. We then choose auxiliary thresholds and finally
$\delta$. In particular no threshold depends on an unknown
positive lower bound for a coordinate weight.

\subsection{One row with a prescribed initial string of zeros}

In Cases 1 and 2 below, unqualified old indices run from $0$ to $m-2$.

We prove \eqref{eq:scalar}. For a row supported on indices at least
$r\ge3$, use the three true fast poles, no fast extras, and an
old list for the old row starting at index $r-3$. The length is
at most $3+U(m,r-3)\le U(n,r)$ by \eqref{eq:cost}.
Equation~\eqref{eq:oldprotect} gives the required margin for the
slow tests. This also handles any row with no head mass.

Now $r\le2$ and $X>0$. It suffices to attain $n+t$, since
$n+t\le2n-1-r$. We can put aside the terminal old weight.
Its transform has constant positive numerator, so every list
under consideration is strict for that coordinate from degree
$n-1$ onwards. We add its margin back at the end. Take a small
fixed $\epsilon>0$.

\paragraph{Case 1. Substantial old mass.}
Suppose $U_0\delta^{m-1}>\epsilon X$. Choose $0<\sigma<1$ small
and let $b$ maximize $v_b\sigma^b$ over the nonterminal old indices.
Then
\[
             v_b\ge\sigma^{m-2}U_0,\qquad
             v_i\le\sigma^{b-i}v_b\quad(i<b).
\]
Choose the smallest integer $d\in[0,b]$ such that
\begin{equation}\label{eq:splitpoint}
               \sum_{i<b-d} v_i\delta^{i+d+1}
                             \le\sigma v_b\delta^b .
\end{equation}
This holds at $d=b$. Put $h=b-d$. Take $E=(z+\gamma)^h$.
In the old system truncate the row by deleting the weights at
indices below $b$. Choose its list by the old one-row bound and
prepend $d$ copies of $-A$ in old units. Then transport this list.
The sum of the numbers of fast and slow nodes is at most
\[
                   3+h+d+2m-1-b=2m+2\le n+t .
\]

We check that the deleted weights cannot spoil any test. The
index $j$ counts slow factors as in \eqref{eq:split}.

\begin{itemize}
\item For $j<d$ all old contributions are nonnegative by
\eqref{eq:padding} and Lemma~\ref{lem:old}. By minimality of $d$,
the sum in \eqref{eq:splitpoint} at $d-1$ was too large.
Some $i\le b-d=h$ therefore satisfies
$v_i\delta^{i+d}\ge\sigma v_b\delta^b/m$.
Its contribution is at least
$c_1 v_i\delta^{\max(i,j)}\ge c_1\sigma v_b\delta^{b-1}/m$.

\item For $d\le j<b$, coordinate $b$ contributes at least
$c_1v_b\delta^b$ because $j+h\ge b$. A negative term is possible
only for $j-i>d$, by \eqref{eq:padding}. For such an index
$i<b-d$ and $\delta^j\le\delta^{i+d+1}$. By \eqref{eq:splitpoint}
the total negative part is at most $C_2\sigma v_b\delta^b$.

\item For $j\ge b$ the truncated row contributes at least
$c_1 v_b\delta^j$ by \eqref{eq:oldprotect}. The discarded weights
contribute at most $C_2 m\sigma v_b\delta^j$ in absolute value.
\end{itemize}

Choose $\sigma$ small enough for both subtractions.
Through $j=m-2$ the resulting positive bounds dominate $C_2X$
for small $\delta$, since
$v_b\ge\sigma^{m-2}U_0$ and $X<U_0\delta^{m-1}/\epsilon$.
For $j\ge m-1$ the head contribution is itself positive by
\eqref{eq:head}. All bounds have a positive margin relative
to the retained mass for fixed sufficiently small $\delta$.

\paragraph{Case 2. Small old mass on the terminal scale.}
Suppose $U_0\delta^{m-1}\le\epsilon X$. If $W\le\epsilon X$, use
$E_*$ and the true slow list. At these $m$ tests the head contributes
at least $c_1X$ by \eqref{eq:allhead}, and the total old error
is at most $C_2m\epsilon X$ by \eqref{eq:oldabs}. Small $\epsilon$
suffices.

Otherwise let $i$ attain $W>\epsilon X$. Use $h=\max(3,i)$,
$E=E_h$ and $d=t-h$ copies of $-A$ before the true slow list.
Both choices in this case have size $n+t$. For $j\le m-2$ all
old indices $k\ge i$ contribute nonnegatively. For $k>j$ this
is Lemma~\ref{lem:old}. For $k\le j$ and $i\ge3$, we have
$j-k\le m-2-i\le d$. For $i<3$ use
$j\le d+1+(m\bmod 2)$. These are the two parts of \eqref{eq:padding}.

The chosen index $i$ itself contributes at least
$c_1W\delta^{\max(0,j-i)}$. A term from $k<i$ can hurt only at
$k<j$, and then
\[
 v_k |F_{kj}|\le C_2 W\delta^{j-k}
                     \le C_2 W\delta^{1+\max(0,j-i)}.
\]
By \eqref{eq:matched} the head can cost at most
$C_2 W\delta^{j+2}/\epsilon$. Both errors are smaller than the
positive contribution for small $\delta$. For $j\ge m-1$, the old
sum in absolute value is at most $C_2mU_0\delta^j\le C_2m\epsilon X b_j$.
Use \eqref{eq:head} with $\epsilon$ sufficiently small. This proves
\eqref{eq:margin} in the second case as well. Restoring the terminal
weight proves the one-row assertion.

\subsection{When different rows allow different groups}

The matching in Theorem~\ref{th:groups} tells us how many extra
nodes we can afford. We show that this allowance works for
\emph{every} choice of the weights within each allowed set.
Let $I$ be the set of row indices for which the new head is
allowed. A row may belong to $I$ even if its actual head weight
is zero. We omit zero rows throughout, as this can only reduce
the matching weight required for the remaining rows.

Delete the head from the graph of allowed choices. Denote the
maximum matching weight in this old graph by $M_0$, and the
weight after also deleting row $r$ by $M_{-r}$. An empty graph
has weight zero. For any $r\in I$ we can add the edge from $r$
to the head to a matching of the remaining rows. Thus
\begin{equation}\label{eq:allowance}
                         M\ge t+M_{-r}\qquad(r\in I).
\end{equation}
By induction we can handle the old parts of all rows with $M_0$
extras, or of all but row $r$ with $M_{-r}$ extras. With no old
rows to handle, use the true old poles alone.

Rows outside $I$ need no special treatment. For any chosen number
$h$ of fast extras, the right side of \eqref{eq:oldprotect} is at
least
\[
  c_1\delta^{j+h}\sum_{i=0}^{\min(j+h,m-1)}v_i .
\]
This sum includes every old coordinate reachable at degree
$3+h+j$, including the terminal one when $j+h\ge m-1$. The earlier fast
tests were checked in Section~\ref{sec:transfer}.

If $I$ is empty, transport the old list with no fast extras.
If $I=\{r\}$, transport the list for all other rows in this way
and merge it with the one-row list just proved for $r$. Both
lists contain the full new spectrum, so only the extras add.
They cost at most $M_{-r}+t$, as required by \eqref{eq:allowance}.
We may now assume $|I|\ge2$.

\paragraph{Some row $r\in I$ has $W\le\epsilon Z$.}
Choose $E_*$ and use the old list for all rows except $r$.
On row $r$ the head and terminal coordinate together contribute
at least $c_1 Z b_j$ by \eqref{eq:allhead}. Every other old term
has magnitude at most $C_2 W b_j$ by \eqref{eq:oldabs}, so their
sum cannot destroy the bound for small $\epsilon$. For all retained
rows \eqref{eq:oldprotect} and \eqref{eq:allhead} apply together.
Here $h=t\ge m-1$ ensures that every old index is covered even at
$j=0$. The cost is at most $t+M_{-r}$.

\paragraph{Every row in $I$ has $W>\epsilon Z$.}
In each such row choose an index $i\le m-2$ attaining $W=v_i\delta^i$.
Let $k$ be the largest chosen index and take $h=\max(3,k)$ and
$E=E_h$. Whenever the old list is strict for the old part of
such a row, \eqref{eq:oldprotect} gives at least $c_1W\delta^j$
because $i\le h$. The head can lose at most
$C_2 W\delta^{j+2}/\epsilon$. It remains to choose the old list.

If $k\le2$, take the old list for all rows. We claim that
$3+M_0\le M$. In a matching of weight $M_0$ at most one row in
$I$ can take the most expensive old group. Choose another row
$r\in I$. Deleting it loses at most the second largest old cost.
This cost is zero by convention for $m\le6$. It is $2,3,4$ for
$m=7,8,9$ respectively and $t-6$ for $m\ge10$. In each case it
is at most $t-3$, so \eqref{eq:allowance} gives the claim.

If $k\ge3$, reserve a row $r\in I$ attaining $k$. Take the old
list for all the others. In row $r$ omit old weights at indices
below $k$ and use the one-row bound \eqref{eq:scalar} for the
truncated old part. Merge these two lists, sharing the true poles.
The second list needs at most $m-1-k$ extras. Including the $k$
fast extras, the total cost is at most
\[
           k+M_{-r}+(m-1-k)\le t+M_{-r}\le M.
\]
The margins survive the merger. In row $r$, \eqref{eq:oldprotect}
gives at least $c_1W\delta^{\max(0,j-k)}$ on the truncated part.
As in Case~2, an omitted weight can hurt only at an index $i<j$,
at cost at most $C_2 W\delta^{1+\max(0,j-k)}$. The head error
remains smaller as well. This proves the required margin for
every row.

\begin{proof}[Conclusion of Theorems~\ref{th:groups} and \ref{th:profile}]
At each step we transport one list from the old finite collection.
We may also merge it with a single one-row list. There are finitely
many choices for that list and for the fast extras, irrespective
of the number of rows. All margin estimates apply separately to
each row with the same constants. We can therefore choose a single
sufficiently small rational $\delta>0$ for the upper estimates and
all the lower bounds. This completes the induction.

Positive diagonal
normalization gives the stated subgenerators. The value for all
starts follows by summing the costs. Explicitly, $A_n=n+B_n(g_n)$
starts at $6,8,10$ and satisfies $A_{m+3}-A_m=3+2\floor{m/2}$.
The expression in Theorem~\ref{th:profile} has these same initial
values and differences, as one checks separately for the two
parities of $m$. Every cost is positive, so fewer than $g_n$
starts cannot attain the full value.
\end{proof}

\section{What a single waiting time can tell us}\label{sec:discussion}

For a single waiting time $Y$, moment inequalities can rule out small
representations. For example, with $m_j=\mathbb E[Y^j]$ and $k\ge1$,
consider
\[
              \left(\frac{m_{k-1}m_{k+1}}{m_k^2}-1\right)^{-1}
                  -(k-1).
\]
For $1\le k\le5$ this is a lower bound on the number of transient
states even when returns are allowed~\cite[Theorem~1.1]{Moments}.
It therefore cannot exceed 30 on any start in Table~\ref{tab:orders}.
Even access to the full distribution of each waiting time would not
close the gap if we merely took the largest of the separate acyclic
orders. That maximum is 56. The requirement of using the same rates
for all starts accounts for the increase to 162.

\subsection{Stability and limits}

The compactness argument in Proposition~\ref{prop:union} used only
convergence of Laplace transforms to proper laws with no mass at zero.
It thus proves a useful stability statement. For fixed $p$ and a
fixed size bound, tuples admitting a common acyclic chain within
that bound are closed under weak convergence to such laws.
For the tuples attaining Theorem~\ref{th:groups}, all sufficiently
nearby tuples of starts on the same allowed states therefore have
the same minimum. This includes a relatively open set of tuples
positive on every allowed state. The proof gives no quantitative
radius for those neighborhoods.

Do the exact costs survive changes to the generator as well?
For the examples as constructed, the lists can have many zero
coefficients. The following perturbation removes those zeros
without losing any of the lower bounds.

\begin{corollary}[Positive rates throughout]\label{cor:open}
For every $n\ge4$ there is a nonempty open set in the space of
real $n$ by $n$ matrices consisting of transient subgenerators
with simple real spectrum, strictly positive off-diagonal entries
and strictly positive exit rates, on which the full formula of
Theorem~\ref{th:groups} holds with the same groups and designated
states.
\end{corollary}

\begin{proof}
Use the fixed unnormalized $H$ of Section~\ref{sec:construction}
and replace $e_0$ by $b_\epsilon=(I-\epsilon H)^{-1}e_0$.
This column is strictly positive by irreducibility, and tends to
$e_0$ as $\epsilon\downarrow0$. Fix all the finite collections of
lists in the upper bound. If a list was chosen for row $w$, then
for $i\le j$ the change in $(P_j(H)e_0)_i$ is $O(\epsilon)$
uniformly over those lists and degrees. Hence the terms with
$i\le j$ retain at least half the lower bound in \eqref{eq:margin}
for small $\epsilon$.

For $i>j$, divide $P_j(z)-P_j(1/\epsilon)$ by $z-1/\epsilon$.
The quotient $R$ has degree at most $j-1$ and
\[
 P_j(H)b_\epsilon=P_j(1/\epsilon)b_\epsilon
                                  -\epsilon^{-1}R(H)e_0 .
\]
The second term vanishes at $i>j$ by the subdiagonal structure,
and the first is strictly positive since all nodes are negative.
For fixed small $\epsilon$, finiteness now gives a lower bound
$c_\epsilon\sum_i w_i$ at every test on each row assigned to its
list, with $c_\epsilon>0$.

Normalize by $S_\epsilon=\diag((-H)^{-1}b_\epsilon)$ and
$T_\epsilon=S_\epsilon^{-1}HS_\epsilon$. For a probability start
$\alpha$ use the list chosen for $w=\alpha S_\epsilon^{-1}$.
The test bound is uniform over all such starts, since
$\sum_i w_i\ge1/\max_i(S_\epsilon)_{ii}$. In a neighborhood of
$T_\epsilon$, move the marked true nodes continuously with the
simple real eigenvalues, keep all extras fixed and sort. The
coefficient columns vary continuously. The finitely many uniform
margins thus preserve every upper bound, even though the choice
of list depends on the starts.

The lower bounds for the finitely many designated tuples hold in
a neighborhood of the original normalized matrix, by the closedness
argument above. As $T_\epsilon$ tends to that matrix, take $\epsilon$
small enough for both arguments. All exits are already positive.
Increase the zero off-diagonal entries slightly and take a small
open ball about the resulting matrix. This preserves the strict
exit signs, the simple negative spectrum and all the bounds.
\end{proof}

\subsection{A finite way to witness the gap}

The separation can be seen using finitely many exact transform
values. The following elementary observation also specifies what
kind of robustness the argument gives.

\begin{proposition}\label{prop:finite}
Consider a tuple of proper absorption laws with no mass at zero.
Suppose they have a common denominator of degree $d$ and
no common acyclic representation with at most $L$
states, where $L\ge1$. At any $d+L-1$ distinct positive arguments
the vector of their Laplace transform values has strictly positive
distance from the vectors obtained using at most $L$ common
acyclic states.
\end{proposition}

\begin{proof}
Pad shorter lists to length $L$ by unused stages. If the distance
were zero, compactify the ordered rates and pass to limiting
weights as in Proposition~\ref{prop:union}. Each resulting rational
function agrees with its target at the chosen arguments.
Let $k$ count the finite positive limiting rates. The denominator
has degree at most $k$ and the numerator at most $k$. With no
infinite rate the numerator has degree at most $k-1$, with the
zero polynomial allowed.

If there is no zero rate, each limit also agrees at zero, by
normalization. After clearing denominators the difference has
degree at most $d+L-1$, since either $k<L$ or the limiting transform
is strictly proper. It has $d+L$ distinct zeros. If a zero rate
occurs, then either $k\le L-2$ or there is no infinite rate.
In either case the cleared difference has degree at most $d+L-2$
and the positive arguments alone suffice. Thus the rational
functions agree identically. Removing the extreme rates as in
Proposition~\ref{prop:union} gives the excluded representation.
\end{proof}

For the nine designated starts of Table~\ref{tab:orders}, this
gives 190 common arguments per transform to rule out 161 states.
The distance is a property of the particular laws and the chosen
arguments. We have no useful uniform lower bound on it and hence
no estimate here of how many observed jobs would be needed.

\subsection{Open questions}

What is the optimal leading constant for
the largest possible common order? Our bounds leave a range from
$1/6$ to $1/2$, or from $1/6$ to $1/4$ if a shortest path uses
every state. How large can $C_1(T)$ be for a general real-spectrum
generator of size $n$? It grows only linearly on our examples.
The contact proof gives a quadratic upper bound in general because
it controls all coordinates at once. The proof also gives no lower
bound on the gaps between rates. The small rational scales in
the construction are chosen successively for each fixed $n$.

\section*{Code and verification}\label{proof-checks}

The \href{https://github.com/Krymonota/coxian-order}{companion repository
\texttt{Krymonota/coxian-order}} contains the \TeX{} source, arithmetic
checks and Lean files.
\IfFileExists{./revision.tex}{The exact sources are at \href{https://github.com/Krymonota/coxian-order/tree/681fb986e29a99e9beae6fa04cb50f0e6fd66649}{commit \texttt{681fb986e29a}}.
\space}{}
The Python checks use rational arithmetic for the five-state
example, the initial matrices, the coefficient calculations
and Appendix~\ref{app:seven}. Integer calculations reproduce
Table~\ref{tab:orders} and Figure~\ref{fig:choices}.

The formal proof of the upper bound starts with a real matrix
with nonnegative off-diagonal entries and nonpositive row sums.
Its characteristic polynomial must split over the reals with all
roots strictly negative. In the namespace \texttt{Coxian.Greedy},
\texttt{uniform\_mixtures\_paths} constructs one sorted rate list
for all initial probability vectors. Each vector has normalized
nonnegative weights giving its resolvent transform for every
real argument $s\ge0$. Both length bounds of
Theorem~\ref{th:upper} hold for that list.

The theorem \texttt{common\_serial\_paths} gives the sharper
bound \eqref{eq:greedy} from an ordered list annihilating the
exit column. The formal proof counts off-diagonal jumps before
exit, so $k$ jumps give $k+1$ holds. The correspondence between
transforms and absorption laws, and the choice of a least
denominator, are justified in the paper. For the lower construction,
\texttt{Coxian.Cut.extra\_count} proves the four-test obstruction
in Lemma~\ref{lem:cut} after translating the nodes by $1/2$.
The residue calculation, limiting construction and matching
argument use the written proof.

The paper, figures and \TeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The code is licensed under the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.

\paragraph{Contributions and use of AI.}\leavevmode\phantomsection\label{ai-use}%
I chose to investigate the cost of using a single model for
several starting states. I asked what this costs in practice, how
the bounds compare with earlier results and how a reader could
follow the construction without running the code.

OpenAI Codex, including GPT-6.3 Astra, searched the literature,
developed the construction and proofs, wrote the code and drafted
the paper. At my request, separate Codex runs checked the
arguments and extended the formal proof to all starting
distributions.

My review of the paper and its revisions focused on the main
claims and how the construction works. I did not check the
derivations or code in detail.

\appendix
\section{The initial matrices of sizes four, five and six}\label{app:seeds}

One construction gives all three bases for the induction.
Use zero-based indices, let $\ell=n_0-2\in\{2,3,4\}$, and put
$d=1000$, $h=d^{-2}$. Let $J_0$ be the adjacency matrix of a path
on $\ell$ vertices, with ones on both adjacent diagonals and zero
elsewhere. Start with the block $J=J_0-dI$ and add two coordinates.
Outside $J$ the only nonzero entries of the matrix $H$ are
\[
  H_{\ell-1,\ell}=h,\qquad
  H_{\ell-1,\ell+1}=H_{\ell,\ell-1}=1,\qquad
  H_{\ell,\ell}=2,\qquad H_{\ell+1,\ell}=3 .
\]
For example, before the final shift the four-state matrix is
\[
                 \begin{pmatrix}
                   -d&1&0&0\\1&-d&h&1\\0&1&2&0\\0&0&3&0
                 \end{pmatrix}.
\]
The actual matrix used in Section~\ref{sec:construction} is $H-3I$.
We work before the shift and translate every node by $-3$ at the
end, so that each factor $H-yI$ is unchanged. The matrix is
irreducible and has the required subdiagonal structure.

\subsection{Locating all the poles}

Let $Q_i$ be the leading principal determinant of size $i$ of
$zI-J$, with $Q_0=1$, and write $Q=Q_\ell$. Put $D=\det(zI-H)$
and $G=(zI-H)^{-1}e_0$. Elimination of the last two coordinates gives
\begin{align}
 D&=z(z-2)Q-(3+hz)Q_{\ell-1},\label{eq:seedD}\\
 G_\ell&=z/D,\qquad G_{\ell+1}=3/D,\notag\\
 G_i&=[(zI-J)^{-1}]_{i,0}
        +\frac{(3+hz)Q_i(z)}{Q(z)D(z)},\qquad 0\le i<\ell .
                                                        \label{eq:seedN}
\end{align}
Indeed the feedback at the last path vertex is
$g(z)=(3+hz)/(z(z-2))$. The entries of the path resolvent from
the first vertex to the last and from the last to $i$ are
$1/Q$ and $Q_i/Q$ by expansion of the cofactors.

Let $\lambda_1<\cdots<\lambda_\ell$ be the eigenvalues of $J_0$,
and $\beta_i=-d+\lambda_i$. For $\ell=2,3,4$ the lists are
\[
 (-1,1),\qquad(-\sqrt2,0,\sqrt2),\qquad
 (-\varphi,-1/\varphi,1/\varphi,\varphi),
 \qquad \varphi=(1+\sqrt5)/2.
\]
We claim there is one low root in each interval
$(\beta_i,\beta_i+\Delta)$, with $\Delta=1/300000$.
For $-2\le w=z+d\le2$,
\[
                     0<g(z)<3/[(d-2)d]<\Delta .
\]
The $i$th eigenvalue of $J_0+g(w-d)e_{\ell-1}e_{\ell-1}\T$ lies
in $[\lambda_i,\lambda_i+\Delta)$ by the min-max principle.
The left endpoint is excluded because consecutive path determinants
have no common root, by the recurrence
$Q_i=(z+d)Q_{i-1}-Q_{i-2}$. This continuous eigenvalue crosses
$w$ between $\lambda_i$ and $\lambda_i+\Delta$, giving the claim
by \eqref{eq:seedD}.

On $[-1,3]$ we have $Q>0$ and
$0<Q_{\ell-1}/Q\le1/(d-3)$ by the norm of the path resolvent.
The signs of $D$ at $-1,0,2,3$ are $+,-,-,+$, respectively.
Thus the two high roots satisfy $-1<u<0<2<v<3$. All roots are
now accounted for and are simple. After the shift all are negative.
Since no root of $Q$ is a root of $D$, the numerator $N_i=DG_i$
for $i<\ell$ has at each true root $z$ the value
\begin{equation}\label{eq:values}
                     N_i(z)=\frac{(3+hz)Q_i(z)}{Q(z)}.
\end{equation}
In particular coordinate zero sees all the poles.

\subsection{The lower bound from the first coordinate}

Put $L=-d+3$. On $[-1,3]$,
\[
 \frac{\dd}{\dd z}\log\frac{Q(z)}{(3+hz)(z-L)^{\ell-1}}
 \ \ge\ \frac{\ell}{d+5}-\frac{\ell-1}{d-4}
                       -\frac1{2d^2}>0 .
\]
Here each path root is within two of $-d$. Integrating from $u$
to $v$ gives
\[
            \frac{N_0(u)}{N_0(v)}>
               \left(\frac{v-L}{u-L}\right)^{\ell-1}.
\]
Stop a candidate sorted list after the final low root and all its
ties. Let $E$ be the product over extra factors already used.
For every such node $y$,
$(v-y)/(u-y)\le(v-L)/(u-L)$ since $y<L$.
If there are at most $\ell-1$ extras in this prefix, its coefficient
is therefore
\[
                  \frac{E(v)N_0(v)-E(u)N_0(u)}{v-u}<0 .
\]
This follows by canceling the low poles and summing the two remaining
residues. It rules out a list shorter than $n_0+\ell$.

\subsection{Lists for all allowed starting indices}

For rows supported on indices at least $r=0$ or $1$ use the true
nodes and the extras
\[
                 \beta_1,\ldots,\beta_{\ell-1},\quad
                 \beta_\ell-1/10.
\]
For $2\le r\le\ell+1$ use the first $e=\ell+1-r$ unmodified
$\beta_i$ as extras. Write $E$ for the extra product and $e=\deg E$
in both cases. The lengths are precisely $U(n_0,r)$ from
\eqref{eq:scalar}. We check strict positivity in every required
coordinate from its first reachable degree.

\paragraph{Before all low factors have been used.}
Here $j<\ell+e$, so $j\le7$. Work in $w=z+d$ and apply the prefix
to $H+dI$. In the power expansion separate paths that stay in
the first $\ell$ coordinates from those that visit a high coordinate.
For paths of the first type the matrix is $J_0$. First replace
the translated low true roots by the $\lambda_i$. On the pure
path the positive parts of the true prefix columns are
\[
 \begin{array}{c|cccc}
 \ell & j=0 & j=1 & j=2 & j=3\\ \hline
 2 &(1)&(1,1)&&\\
 3 &(1)&(\sqrt2,1)&(1,\sqrt2,1)&\\
 4 &(1)&(\varphi,1)&(2,\sqrt5,1)&(1,\varphi,\varphi,1).
 \end{array}
\]
They follow by multiplication. All other entries are structural
zeros. By \eqref{eq:insert} adding each extra preserves the previous
lower bounds and multiplies the last column by the gap to the largest
path root. These gaps are at least one except for a single possible
gap of $1/10$. Every reached entry is therefore at least $1/10$.

Restoring the actual low roots changes each sorted node by at most
$\Delta$, even at ties. Every factor on $J_0$ has maximum absolute
row sum at most four. By telescoping, a product of $j\ge1$ factors
changes by at most
\[
                        j4^{j-1}\Delta\le 7\cdot4^6/300000<1/10 .
\]
The strict signs persist. The proof with no extras also gives the
initial sign condition, since $1+(n_0\bmod 2)<\ell$.

For a fixed output let $b_k$ be the weight of the length-$k$ paths
in $(H+dI)^ke_0$ visiting a high coordinate. All entries of $H+dI$
are nonnegative. Insert a self-loop just after the first high visit.
The loop has weight at least $d$ and the operation is injective by
deleting that loop, so $b_{k+1}\ge d b_k$. Every translated low node
has absolute value at most two. The visiting contribution of a monic
prefix of degree $j$ is consequently at least
\[
             b_j-\sum_{k<j}\binom jk2^{j-k}b_k
                    \ \ge\ b_j\big[2-(1+2/d)^j\big]\ge0 .
\]
It is positive if $b_j>0$, as is the case at every reachable high
output by the subdiagonal path and the available loops.

\paragraph{The final two tests.}
For a numerator $N$ these are
\[
            \frac{E(v)N(v)-E(u)N(u)}{v-u},\qquad E(v)N(v).
\]
For $N(z)=z$ the signs follow from $u<0<v$ and positivity of $E$
at both roots. For $N(z)=3$ observe that each extra factor is
positive and strictly increasing on $[u,v]$. Thus $E(v)>E(u)$ if
$E$ is nonconstant. With $E=1$ the first test is zero, one step
before the last coordinate is reached.

For a required low coordinate $i$ use \eqref{eq:values}.
When $e+i\ge\ell+1$, on $[-1,3]$ we have
\[
 \frac{\dd}{\dd z}\log\frac{E(z)(3+hz)Q_i(z)}{Q(z)}
      \ \ge\ \frac{\ell+1}{d+5}-\frac{\ell}{d-3}>0 .
\]
For the only other case, $i=0$ and $e=\ell$, the ratio
$E/Q=(z-\beta_\ell+1/10)/(z-\beta_\ell)$ makes the logarithmic
derivative at least
\[
                       \frac1{3d^2+3}-\frac1{10(d-3)^2}>0.
\]
Thus both tests are positive whenever required. Taking the smallest
of the finitely many positive entries gives the margin
\eqref{eq:margin} and completes the initial cases.

\section{Seven states with all rates specified}\label{app:seven}

Here is a case small enough to reproduce without choosing any
unspecified scale. Use the four-state matrix in Appendix~\ref{app:seeds}
with $d=10$ and $h=d^{-2}$ in place of the earlier values. Subtract
$3I$ as before and apply \eqref{eq:attachment} with $\delta=1/200$.
We check the required signs directly for this choice. No assertion
about how small $\delta$ must be in the general induction is needed.

\begin{proposition}\label{prop:seven}
The normalized chain has $C_1=11$ and $C_p=13$ for $p\ge2$.
More precisely, restrict all starts to any one nonempty subset of
the seven states. Let $g$ and $k$ be the maxima of the two cost
rows over the allowed columns in the following table.
\[
 \begin{array}{c|rrrrrrr}
     \text{State }i&0&1&2&3&4&5&6\\ \hline
     g_i&4&3&3&0&0&0&0\\
     k_i&0&0&0&2&1&0&0
 \end{array}
\]
The largest minimum size is $7+\max(g,k)$ for one start and
$7+g+k$ for two or more starts.
\end{proposition}

For example, the seven individual orders are $11,10,10,9,8,7,7$.
No mixture is harder than state zero. A chain for both states
zero and three needs two more stages than a chain for state zero
alone.

\begin{proof}
We give the finite inequalities used in the proof and describe how
to reproduce them below. All seven poles are simple, negative and
visible from each coordinate. With $b=49/100$ we have two poles
below $\rho$ and three below $-b$, with $\rho<-b$.

\paragraph{Lists that suffice.}
Every list starts with the seven true nodes as a multiset. Add the
specified extras, then sort. Write $A_0=O_0=\varnothing$, take
$\theta=1/100$ and let $A_4$ consist of the roots of $E_*$ from
\eqref{eq:sharp} with $t=4$. Set
\[
  \begin{split}
   A_3&=\{-1+\theta,-1-2\theta,-1-2\theta-14\theta^2\},\\
   O_1&=\{-12.1\delta\},\qquad O_2=\{-14\delta,-12.1\delta\}.
  \end{split}
\]
For each of the nine pairs $(g,k)$, the list with extras $A_g$
and $O_k$ passes every coordinate test for $g_i\le g$ and $k_i\le k$.
This proves the simultaneous upper bound. It also suffices for
one row if $g=0$ or $k=0$.

For a single mixture with both costs positive we can use fewer
extras. Compare two lists, one with extras $A_g$, the other with
$O_2$ and $g-2$ copies of $-1$. Write $A[j]$ and $B[j]$ for the
two columns $P_j(H)e_0$. The table lists exactly the degrees
with a negative entry on the indicated coordinates.
\[
 \begin{array}{c|c|c|c}
 g&\text{Coordinates tested}& A & B\\ \hline
 4&0,\ldots,6&9&5,7\\
 3&1,\ldots,6&8&4,6
 \end{array}
\]
For every listed pair $j,r$ of bad degrees in the same row of
the table, $A[j]+B[r]/50$ is strictly positive on those coordinates.
A nonnegative row failing the first list must therefore pass the
second. Both have length $7+g$.

\paragraph{What the first three states force.}
Each head state $i$ needs at least $g_i$ extras at or below $-b$.
For state zero we apply Lemma~\ref{lem:cut}. Its proof uses
only the root counts and visibility verified here to locate the
cut. For state two the
same proof at $\rho$ uses $E(z)(z+c)$ in place of $E(z)$ in
\eqref{eq:cut}, by \eqref{eq:det}. This product has only real
roots, so it must have degree at least four. Thus $\deg E\ge3$.

For state one, cut at $-b$. Write $P$ for the product of the
three true factors already used. The following three signs give
the additional test needed for this state.
\[
       \coef P(z)(z+b)^j(z+1+6a)(G_H(z))_1<0,\qquad j=0,1,2 .
\]
If at most two extras had been used, their product $E$ would
be a nonnegative combination of these powers of $z+b$. Replacing
$(z+b)^j$ by $E$ would still give a negative value. Yet for the
next node $y>-b$ we have
$z+1+6a=(z-y)+(1+6a+y)$. The value is a positive combination
of the next test and the test at the cut, a contradiction.

\paragraph{Why the old costs add.}
If $k>0$, take an old state $i$ with $k_i=k$. When $g>0$ include
also a head state forcing $g$ extras. Suppose there are at most
$g+k-1$ extras in total. Stop after the fifth true pole and its
ties. Write $u<v$ for the two remaining poles and $N_i$ for the
numerator of $(G_H)_i$. The point $L=-10\delta$ lies between the
fifth pole and $u$. Both $N_i(u)$ and $N_i(v)$ are positive and
\[
 \frac{N_i(u)}{N_i(v)}
 \left(\frac{u+b}{v+b}\right)^4
 \left(\frac{u-L}{v-L}\right)^{k-1}>\frac{51}{50}.
\]
Among the extras already used, mark $g$ at or below $-b$.
There are at most $k-1$ others, all below $L$. Since
$(u-y)/(v-y)$ decreases with $y$ and $g\le4$, the product $E$
of all these extra factors satisfies $E(u)N_i(u)>E(v)N_i(v)$.
The two-pole test in Appendix~\ref{app:seeds} is negative.
This proves the lower bound for two starts. Taking each state
alone gives the separate lower bounds for one start.
\end{proof}

\paragraph{Reproducing the signs.}
In \texttt{checks/seven.py} all interval endpoints are rational.
There is one sign change of $D$ across each of
\[
 (-9/8,-1),\quad(-1,-7/8),\quad(-5/8,-3/8),\qquad
       \delta(j,j+1)\quad(j=-14,-12,-4,-1).
\]
These seven brackets exhaust the degree. Bisect each 160 times.
Evaluate $Q$ and the numerators in \eqref{eq:det} and
\eqref{eq:oldres} on the resulting intervals to check the cuts
and pole visibility. For the column tests start with $e_0$ and
multiply by $H-yI$ for each successive node $y$. This also checks
the three signs for state one by using the indicated factors in
place of a sorted prefix. The script checks the numerator and
determinant identities independently by evaluating the cofactors
at eight integers, enough by degree. All sign decisions use
strict interval bounds or exact zeros.

\end{document}